\documentclass[12pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,tabularx,microtype,fancyhdr,xcolor,tikz}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{122F41}
\definecolor{sea}{HTML}{006B63}
\definecolor{rust}{HTML}{A1421B}
\definecolor{slate}{HTML}{465D6C}
\definecolor{line}{HTML}{BBCFD0}
\definecolor{wash}{HTML}{E2F1EC}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksopen=true,
 bookmarksopenlevel=1,bookmarksnumbered=true,
 pdfauthor={Zhongpai Gao},
 pdftitle={Tensor Geometry of Distributional Realizability: Matching, Stability, and the Cost of Sharing}]{hyperref}
\renewcommand{\headrulewidth}{.35pt}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrulewidth}{0pt}%
 \fancyfoot[L]{\footnotesize\sffamily\color{slate}Matching, stability, and the cost of sharing}}
\newcommand{\partpage}[2]{\clearpage\section[#1]{\color{ink}#2}}
\newcommand{\room}[1]{\par\begingroup
 \vskip0pt plus #1\penalty-100\vskip0pt plus -#1%
 \vskip#1\penalty9999\vskip-#1\vskip0pt\endgroup}
\newcommand{\topic}[2]{\room{9\baselineskip}\subsection[#1]{\color{ink}#2}}

\newcommand{\lead}[1]{\par\smallskip{\color{sea}\bfseries #1}\enspace}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\proofdone}{\unskip\nobreak\hfill$\square$\par}
\newcounter{claim}
\newcommand{\result}[3]{\room{8\baselineskip}\par\smallskip
 \refstepcounter{claim}\label{#1}%
 {\bfseries\color{sea}#2 \theclaim.\enspace\color{ink}#3\par}\nobreak}

\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{sea}T5\quad / \quad DISTRIBUTIONAL REALIZABILITY}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{sea}5 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
\pdfbookmark[0]{Tensor Geometry of Distributional Realizability}{title}
{\fontsize{19}{24}\selectfont\bfseries\color{ink}Tensor Geometry of Distributional Realizability:\par}
{\fontsize{17}{22}\selectfont\bfseries\color{ink}Matching, Stability, and the Cost of Sharing\par}
\medskip
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\textbf{Abstract.}
How much can a task lose when an approximately Gaussian representation must become exactly Gaussian? We allow stochastic encoders and worst-case tasks with bounded Lipschitz losses. We compare one representation shared by all tasks with separate decisions under the same marginal constraint. A transport distance with a capped ground cost gives the exact worst increase in common risk. It also gives both worst changes in the price of sharing when the task count can vary. For a fixed number of equally weighted tasks we characterize all possible pairs of changes. Their magnitudes agree for two tasks and can differ for every larger count.

For centered white laws in dimension $d$, measure discrepancy by the root mean square characteristic-function error over uniform directions and standard normal frequencies. At tolerance $\epsilon$, the largest Wasserstein distance of order one to the Gaussian is comparable to $d/\sqrt{d+\log(1/\epsilon)}$ with absolute constants. Capping this expression at the loss range gives all three risk orders. A positive mixture of shifted grids cancels low frequencies while leaving gaps that a task can detect.

For a frozen encoder we give finite-sample bounds under an explicit validation rule. The symmetric frequency grid in LeJEPA Algorithm 1 behaves differently. In three dimensions a distribution on ten spheres matches the Gaussian at every tested frequency in every direction. Even then, each worst change for unit-range losses is at least one eighth. A rational certificate verifies positivity of the ten weights.

\medskip\lead{A binary prediction.} An image shows a left or right arrow with equal probability. Encode its direction $U\in\{-1,1\}$ as a score $Z$. The loss is $(1-U\,\mathrm{clip}(Z,-1,1))/2$. Sending $Z=U$ gives zero loss, mean zero and variance one.
\par Require $Z$ to be standard Gaussian. For each magnitude the best sign is $U$, achievable by sending $Z=U|G|$ for an independent standard normal $G$. The minimum loss is now $\tfrac12\E(1-|G|)_+\approx0.184$ even though the sign still recovers the label perfectly. This is the cost of matching a distribution for one task. What changes when several tasks share the encoder?
\smallskip\lead{A guide to the results.}\par \begin{tabularx}{\linewidth}{@{}Yr@{}}
\toprule
\hyperref[th:price]{What does the distribution alone tell us about sharing?} & \pageref{th:price}\\
\hyperref[th:dimension]{How does the required accuracy depend on dimension?} & \pageref{th:dimension}\\
\hyperref[th:fresh]{How do sample size and projection count enter?} & \pageref{th:fresh}\\
\hyperref[th:radii]{What can no number of directions recover on a fixed grid?} & \pageref{th:radii}\\
\hyperref[th:shells]{How can the ten-sphere example be verified?} & \pageref{th:shells}\\
\hyperref[th:fixed]{How does fixing the number of tasks change the answer?} & \pageref{th:fixed}\\
\bottomrule
\end{tabularx}
\partpage{The decision problem}{Which decisions are shared?}\label{sec:model}
Suppose a sensor must choose one code before it knows which of two tasks will use it. A distribution test admits many codes. An exact Gaussian constraint admits fewer. The common optimum can only get worse. But if the two separate optima get worse even faster, the extra cost of sharing goes down. This distinction determines which risks we compare.

Let $U$ have a fixed law on a standard Borel space. An encoder is any probability kernel from $U$ to a code $Z\in\R^d$. Its marginal law $\mu$ must lie in $\mathcal A$, a class containing the target law $\nu$. A decision chooses an encoder and a reader mode $a$ from a fixed nonempty menu before observing the data. Each mode specifies measurable task costs $c_{j,a}(u,z)$, $1\le j\le m$, satisfying
\[
 0\le c_{j,a}\le s,\qquad
 |c_{j,a}(u,z)-c_{j,a}(u,z')|\le\norm{z-z'},\qquad s>0 .
\]
A mode can specify a tuple of prediction rules. We do not require the menu to contain arbitrary combinations of those rules. Random draws internal to a fixed rule may be averaged into its costs. Write $r_j=\E c_{j,a}(U,Z)$.

For $F$ either the maximum or the arithmetic mean, use the same aggregation throughout. Define
\[
 E^*_{\mathcal A}=\inf F(r_1,\ldots,r_m),\qquad
 I^*_{\mathcal A}=F(\inf r_1,\ldots,\inf r_m),\qquad
 \Gamma_{\mathcal A}=E^*_{\mathcal A}-I^*_{\mathcal A}.
\]
The first infimum uses one decision. Each infimum in the second expression may choose its own encoder and mode. In particular $0\le\Gamma_{\mathcal A}\le s$. All three quantities change when the code law is prescribed. We write $\Delta$ for the value under $\{\nu\}$ minus its value under $\mathcal A$.

\lead{The three questions.}
For a given pair of law classes take suprema over the admissible tasks and menus, with an arbitrary finite task count:
\[
 \mathcal R_E=\sup\Delta E^*,\qquad
 \mathcal R_+=\sup\Delta\Gamma,\qquad
 \mathcal R_-=\sup(-\Delta\Gamma).
\]
The dependence on $s,\nu$ and $\mathcal A$ is implicit. We write $\mathcal R$ for any one of the three. A specific task can ignore the code and have zero change. The lower bounds allow adversarial tasks, even ones that inspect only the code. For a prediction example with two fixed labels, see p.~\pageref{sec:bits}.

\clearpage
\topic{The price of a marginal constraint}{From a law to a task}
Define $\rho_s(x,y)=\min(s,\norm{x-y})$. Let $W_s^{\rm cap}$ be the infimum of expected $\rho_s$ over couplings and $W_1$ the analogous distance using Euclidean cost. Set
\[
 t_s=\sup_{\mu\in\mathcal A} W_s^{\rm cap}(\mu,\nu).
\]
\result{th:price}{Theorem}{One radius for three decisions}
For either aggregation rule, with any finite number of tasks allowed,
\[
 \boxed{\mathcal R_E=\mathcal R_+=\mathcal R_-=t_s.}
\]
Two tasks suffice for the maximum and give at least $t_s/2$ in each direction for the mean. No attainment or convexity assumption is needed.

\lead{Proof.} Given a feasible decision, resample its code from a coupling conditional on the original code alone. This is allowed because the code space is standard Borel and every stochastic encoder is available. Each risk changes by at most the expected capped cost. Use arbitrarily close approximations to the infima. Restriction to $\nu$ gives
$0\le\Delta E^*,\Delta I^*\le t_s$. Subtract to bound each sign.

By transport duality \cite{transport,lilin}, choose 1-Lipschitz $0\le f\le s$ with $v-u$ arbitrarily near $t_s$, where $v=\int f\,d\nu$ and $u=\inf_{\mu\in\mathcal A}\int f\,d\mu$. Indeed on a finite set transport is minimum cost flow by the triangle inequality. Its dual potentials have differences bounded by $\rho_s$. Shift the minimum to zero and extend by $\min(s,\inf_y(f(y)+\rho_s(x,y)))$. Round to a finite $\delta$-net inside radius $R$, sending the exterior to zero. Each law contributes at most $\delta+s\Pr(\|Z\|>R)$ to either error. Let $R\to\infty$, then $\delta\to0$, before taking the supremum over laws.

Use costs independent of the input. Write $r=u$ before restriction and $r=v$ afterwards. A single common mode charging every task $f$ gives $E^*=r$.

\lead{Increasing the price.} Add $m\ge2$ modes, each free on one task and costing $s$ elsewhere. Private costs vanish. The common optimum is $r$ for the maximum and $\min(r,s(1-1/m))$ for the mean. The latter tends to $r$. For two tasks use $f/2$ to secure half the gap.

\lead{Decreasing the price.} Use only $m$ modes, each charging $f$ on one task and $s$ elsewhere. Every private optimum is $r$. The common cost is $s$ for the maximum and $s-(s-r)/m$ for the mean. Thus $-\Delta\Gamma$ is $v-u$ or $(1-1/m)(v-u)$ respectively. Take suprema over finite menus and potentials.\proofdone

\partpage{Population matching}{How much of the code can projections miss?}\label{sec:dimension}
In the matching estimates $\nu=\gamma_d=\mathcal N(0,I_d)$. Every admissible law is centered and white, meaning that its mean is zero and covariance is $I_d$. Take a uniform unit vector $\Theta$ and an independent scalar $T\sim\mathcal N(0,1)$. With $\widehat\mu(\xi)=\int e^{i\xi^\top z}\,d\mu(z)$ define
\[
 D(\mu)^2=\E|\widehat\mu(T\Theta)-e^{-T^2/2}|^2 .
\]
This is a population version of a projected Gaussian matching penalty \cite{jepa}. It includes every direction and integrates over the entire real line. A small value controls low frequencies much better than high ones. We will see why this matters even if the mean and covariance are known exactly.

\result{th:dimension}{Theorem}{A modulus uniform in dimension}
Let $\mathcal A_\epsilon=\{\mu:D(\mu)\le\epsilon\}$ within the centered white laws. For $d\ge1$, $0<\epsilon\le1$, put
\[
 L=\log(1/\epsilon),\qquad
 b_d(\epsilon)=\frac{d}{\sqrt{d+L}},\qquad
 B_{d,s}(\epsilon)=\min\{s,b_d(\epsilon)\}.
\]
With absolute comparison constants,
\[
 \sup_{\mu\in\mathcal A_\epsilon}W_1(\mu,\gamma_d)\asymp b_d(\epsilon),
 \quad \frac{B_{d,s}(\epsilon)}{4096}\le\mathcal R(\mathcal A_\epsilon)\le16B_{d,s}(\epsilon).
\]
The lower bounds on the changes use just two tasks. For unit-range losses, worst changes vanish along a sequence of growing dimensions exactly when $\log(1/\epsilon)/d^2\to\infty$.

\lead{Proof.} Independent coupling costs at most $\sqrt{2d}$, enough for $L\le16d$. For larger $L$ take $R=\sqrt L$ in the explicit bound on the next page. The first term is at most $10d/\sqrt L$. Since $a_d=dv_d$ and $v_d\le(2\pi e/d)^{d/2}$ by integrating $e^{-d\norm{x}^2/2}$ on the ball, the second is at most
\[
 2\sqrt d\,L^{1/4}\exp\{(d/2)\log(eL/d)-3L/4\}
 \le 2\sqrt d\,L^{1/4}e^{-L/2}.
\]
This is at most $2d/\sqrt L$. Thus $16b_d(\epsilon)$ suffices throughout. Apply Theorem~\ref{th:price} and $W_s^{\rm cap}\le\min(s,W_1)$.

\clearpage
\lead{The Fourier cutoff estimate.}
Let $v_d$ be unit ball volume and $a_d=dv_d$ the corresponding sphere area. For any $R\ge1$ and $D(\mu)\le\epsilon$ we use
\[
 W_1(\mu,\gamma_d)\le \frac{2\pi d+2d+2\pi^2d^2/R^2}{R}
 +\left(\frac{v_d a_d\sqrt{\pi/2}}{(2\pi)^d}\right)^{1/2}
 R^{d+1/2}e^{R^2/4}\epsilon .
\]
To prove it, construct a probability density $K$ with transform zero outside the unit ball. Start with
\[
 F(\xi)=\prod_{j=1}^d\cos(\pi\sqrt d\,\xi_j)
 \quad\text{on }[-1/(2\sqrt d),1/(2\sqrt d)]^d
\]
and set it to zero elsewhere. Square the absolute value of the inverse Fourier transform and divide by its integral to obtain $K$. The Fourier transform of $K$ is the normalized autocorrelation of $F$, supported on the difference of the two cubes. This difference lies in the unit ball. The zero trace on each face permits differentiation in the weak sense with no surface term. Plancherel and integration of each squared sine and cosine over its half period give
\[
 \int \norm x^2 K(x)\,dx
 =\frac{\int\norm{\nabla F}^2}{\int |F|^2}=\pi^2d^2 .
\]

Let $p$ denote the signed density obtained by smoothing the difference of the two laws with $R^dK(R\,\cdot)$. Smoothing both laws costs at most $2\pi d/R$ by coupling each draw to its perturbed version. Their individual second moments become $d+\pi^2d^2/R^2$ by symmetry. Plancherel and polar integration give
\[
 \norm p_2^2\le\frac{a_d}{(2\pi)^d}\int_0^R
 r^{d-1}\E_\Theta|\widehat\mu(r\Theta)-e^{-r^2/2}|^2\,dr
 \le\frac{a_d\sqrt{\pi/2}}{(2\pi)^d}R^{d-1}e^{R^2/2}\epsilon^2 .
\]
The final inequality uses the density of $|T|$ on $[0,R]$. Keep the common mass of the two smoothed densities fixed. Transporting the excess via the origin costs at most $\int\norm x\,|p(x)|\,dx$. On the ball of radius $R$ this is bounded by $R\sqrt{v_dR^d}\norm p_2$. On its complement divide the sum of second moments by $R$. This proves the estimate. It is crucial to retain the volume factors when $d$ grows.

\clearpage
\lead{A code on few shifted grids.}
Take $h=\sqrt d/(2\sqrt{d+L})\le1/2$. Think of a Gaussian as a mixture over shifts $u\in[0,h]^d$ of cubic grids $u+h\mathbb Z^d$. For the standard Gaussian density $g$, use the unnormalized measures
\[
 \nu_u=h^d\sum_{k\in\mathbb Z^d} g(u+hk)\,\delta_{u+hk}.
\]
A uniform shift averages $\nu_u$ to $\gamma_d$ by tiling. The goal is to keep very few shifts without changing low frequencies by much.

Match exactly the uniform averages of the following continuous functions of the shift. Include the mass, first and second moments of $\nu_u$, and the real and imaginary parts of
$e^{2\pi i n^\top u/h}$ for $0<\norm n\le\sqrt d$, $n\in\mathbb Z^d$.
The Gaussian sums converge uniformly on the shift cube. A convex combination of at most $32^d$ shifts suffices. Indeed the unit cubes about the integer points fit in a ball of radius $3\sqrt d/2$, so their count is at most $(3\sqrt{2\pi e}/2)^d$. Add $1+d+d(d+1)/2$ moment coordinates and one for convex reduction. The average belongs to the convex hull by compactness. An affine dependence removes one point at a time until at most the dimension plus one remain. This is finite cubature \cite{cubature}.

Let $\mu$ be the resulting weighted sum of the $\nu_u$. Exact moment matching makes it a centered white probability, even though the component masses need not equal one. As a periodic function of $u$, its building block satisfies
\[
 \widehat\nu_u(\xi)=\sum_{n\in\mathbb Z^d}
 e^{2\pi i n^\top u/h}\exp(-\norm{\xi-2\pi n/h}^2/2).
\]
Integrate on the shift cube to compute each Fourier coefficient by tiling. The series converges absolutely and represents the continuous function by uniqueness. In the weighted sum only the constant and the frequencies $\norm n>\sqrt d$ can remain.

For $\norm\xi\le\pi\sqrt d/h$, the discrepancy in the transform is at most
\[
 \sum_{\norm n>\sqrt d}e^{-\pi^2\norm n^2/(2h^2)}
 \le e^{-\pi^2d/(4h^2)}
       \left(\sum_{k\in\mathbb Z}e^{-\pi^2 k^2/(4h^2)}\right)^d
 \le 2^d e^{-\pi^2d/(4h^2)} .
\]
The scalar sum is below two by geometric comparison. Outside this ball use the bound two and the normal tail for $|T|$. Thus
$D(\mu)\le(2^d+2\sqrt2)e^{-\pi^2(d+L)}\le\epsilon$.

\clearpage
\lead{Converting the holes into risks.}
Let $S$ be the union of the selected grids. A standard Gaussian reduced modulo $h$ in one coordinate has density at most $2/h$. Indeed the Fourier series just computed at zero has constant coefficient one after multiplication by $h$, and all nonconstant coefficients sum in magnitude to less than one. By independence the density on the shift cube is bounded by $(2/h)^d$.

The image modulo $h$ of a ball of radius $r$ has volume at most $v_dr^d$, even if it wraps around. Taking $r=h\sqrt d/1024$ and summing over the shifts yields
\[
 \Pr_{\gamma_d}\{\mathrm{dist}(Z,S)\le r\}
 \le 32^d(2/h)^dv_dr^d
 \le (64\sqrt{2\pi e}/1024)^d\le1/2 .
\]
Transport to $S$ therefore costs at least $r/2=b_d(\epsilon)/4096$. This estimate uses the space between grid points. The two laws agree exactly on all moments of degrees one and two.

Set $f(z)=\min\{s/2,\mathrm{dist}(z,S)\}$ and $a=\int f\,d\gamma_d$. We have $\int f\,d\mu=0$ and $a\ge\frac12\min(s/2,r)$. The following menu comparisons work for both aggregation rules.

\begin{itemize}
\item Allow cost pairs $(f,f),(s,0),(0,s)$. Both private minima are zero under either constraint. The relaxed common minimum is zero and the exact common minimum is $a$, since every other choice costs at least $s/2$ on average.
\item Allow $(f,s-f),(s-f,f),(s/2,s/2)$. The common minimum stays at $s/2$. Private minima rise from zero to $a$. Thus the same increase in the private baseline decreases the sharing price by $a$.
\end{itemize}
In particular every worst change is at least $B_{d,s}(\epsilon)/4096$. Only the existence of the displayed law and the Gaussian in the relaxed class was needed for these lower bounds.\proofdone

\lead{Which scale matters?}
A loss bounded by one and a transport distance measured in units of $\sqrt d$ give different criteria. For normalized transport the threshold for vanishing is $L/d\to\infty$. For a unit-range task sensitive to Euclidean motion on scale one it is $L/d^2\to\infty$. Quantitative projection results such as Bobkov and G\"otze \cite{cramerwold} use a different discrepancy on one-dimensional marginals. Here high frequencies are strongly downweighted even on a single line.

\clearpage
\partpage{Finite validation}{What do samples and random directions buy?}\label{sec:fresh}
Freeze a code before drawing $N$ independent examples $Z_i$ and $M$ independent uniform directions $\Theta_j$. Reuse the same batch across directions. First consider a validation design drawing one independent standard normal frequency $T_j$ per direction. It samples the full integral. The fixed grid used in practice is treated next. Put
\[
 \xi_j=T_j\Theta_j,\qquad
 \widehat D^2=\frac1M\sum_{j=1}^M
 \left|\frac1N\sum_{i=1}^N e^{i\xi_j^\top Z_i}
                   -e^{-\norm{\xi_j}^2/2}\right|^2 .
\]
For tolerance $u>0$, let $\mathcal V$ be the centered white laws passing $\widehat D\le u$ with probability at least $1/2$ over fresh validation. This defines a deterministic class of laws. It does not allow an encoder to search the validation observations for an advantageous fit.

\result{th:fresh}{Theorem}{Finite validation and the cost of sharing}
If $u\ge2/\sqrt N$, write
\[
 v=\max\{\sqrt{128/M},\sqrt2(u+\sqrt{8/N})\}.
\]
Extend $B_{d,s}(x)$ by its value at one for $x>1$. Then
\[
 \frac{B_{d,s}(u/2)}{4096}\le \mathcal R(\mathcal V)
 \le 16B_{d,s}(v).
\]
In particular at the joint tolerance $u=2(N^{-1/2}+M^{-1/2})$, for all positive counts,
\[
 \mathcal R(\mathcal V)\asymp
 \min\left\{s,\frac d{\sqrt{d+\log(1+\min\{N,M\})}}\right\}.
\]
For fixed $s>0$ the three changes therefore vanish exactly when $\log(1+\min(N,M))/d^2\to\infty$ as $d$ grows. At the smaller tolerance $u=2/\sqrt N$ the same formula with $N$ in place of the minimum holds for $M\ge N^\alpha$, for any fixed $\alpha>0$, with constants allowed to depend on $\alpha$.

\lead{Proof.} At each frequency the conditional sampling variance of the complex average is $(1-|\widehat\mu(\xi_j)|^2)/N$. Hence $\E\widehat D^2\le D^2+1/N$. Markov's inequality gives pass probability at least $1/2$ whenever $D\le u/2$. This includes the Gaussian. The lower construction of Theorem~\ref{th:dimension} therefore works at tolerance $\min(1,u/2)$.

For the converse, let $D_M$ be the root mean square residual on the same probes using the true transform. By the triangle inequality and the same variance computation,
$\E|\widehat D-D_M|^2\le 1/N$.
No independence between errors on different directions is required.

\clearpage
\lead{Separating the two sources of randomness.}
The $M$ squared population residuals are independent, lie in $[0,4]$ and have mean $D^2$. Thus $\mathrm{Var}(D_M^2)\le4D^2/M$ and, when $D>0$,
\[
 \Pr(D_M^2<D^2/2)\le16/(MD^2),\qquad
 \Pr(|\widehat D-D_M|>\sqrt{8/N})\le1/8 .
\]
If $D>v$, both good events occur together with probability at least $3/4$, and they imply rejection. Hence $\mathcal V$ requires $D\le v$. Apply Theorem~\ref{th:dimension} if $v\le1$ and use independent coupling otherwise.

For the joint tolerance set $q=\min(N,M)$. Both $u/2$ and $v$ are between $1/\sqrt q$ and $12/\sqrt q$. Consequently $d+\log_+(1/x)$ for either argument $x$ is comparable to $d+\log(1+q)$, since $d\ge1$. For $u=2/\sqrt N$ and $M\ge N^\alpha$ we have $N^{-1/2}\le v\le12 N^{-\min(1,\alpha)/2}$. The same comparison proves the last assertion.\proofdone

\lead{A bound for one held-out evaluation.}
For a fixed code and $0<\zeta<1$, the same argument gives, with probability at least $1-\zeta$,
\[
 D\le\max\left\{\sqrt{32/(M\zeta)},
        \sqrt2\big(\widehat D+\sqrt{2/(N\zeta)}\big)\right\}.
\]
If $D$ exceeds the first term the two bad events cost at most $\zeta/2$ each. Otherwise the bound already holds. The empirical number controls the law of that code. To draw a simultaneous conclusion for a fixed finite menu one can divide $\zeta$ by its size before validation. Repeated adaptation to the same examples is outside this guarantee.

\lead{What the two rates mean.}
At the joint tolerance, part of the dependence on $M$ is built into the acceptance rule. Even for $M=1$ the expected squared residual under the null is at most $1/N$. The theorem does not show that every level-controlled test needs a tolerance of order $M^{-1/2}$. When $M$ grows more slowly than every power of $N$, the two displayed bounds at tolerance $2/\sqrt N$ can differ. For example, additional directions need not have the same value as additional examples. Random Fourier features in two-sample tests also raise a distinct calibration question \cite{choikim}.

\clearpage
\partpage{Fixed radial probes}{Why refreshing the directions can be insufficient}\label{sec:radii}
Algorithm 1 of LeJEPA \cite{jepa} draws new directions and uses a trapezoidal rule at 17 knots on $[-5,5]$. Its symmetric grid has eight distinct positive radii. Squared residuals at opposite frequencies coincide and the zero-frequency residual vanishes. Normalize the nonnegative quadrature weights to sum to one, remove the batch multiplier, and denote the resulting mean squared residual by $\widehat D_J^2$. Allow any $J$ positive radii and an optional zero. For each direction use all knots, with the same batch reused throughout. Define $\mathcal V_J$ by the same pass probability as before with $\widehat D_J$.

\result{th:radii}{Theorem}{A fixed radial grid leaves a nonvanishing ambiguity}
For every $d,N,M\ge1$, $J\ge1$, and $u\ge2/\sqrt N$,
\[
 \frac12\min\left\{\frac s2,\frac1{4e(J+2)}\right\}
 \le \mathcal R(\mathcal V_J)\le \min\{s,\sqrt{2d}\}.
\]
Here $e$ is Euler's number. In particular the sharp order is constant for fixed $J$ and unit-range losses, uniformly over the three counts. The lower law matches the Gaussian transform exactly on every tested sphere and gives the same expected squared statistic as a Gaussian for every batch size.

\lead{Proof.} Write a Gaussian as $R\Theta$ with independent radius and uniform direction, including a fair sign in dimension one. For each positive knot $t_j$ let
$g_j(r)=\E_\Theta\cos(t_j r\Theta_1)$.
Match the averages of $1,r^2,g_1,\ldots,g_J$ under the Gaussian radius by a probability on at most $J+2$ radii. For clarity, the barycenter of an integrable finite-dimensional vector is in the convex hull of its values. It lies in the closure by separation. A relative boundary point admits a supporting hyperplane and the vector must then lie in it almost surely, by taking expectations. Reduce dimension until the barycenter is in the relative interior, which belongs to the convex hull by enclosing the point in a small simplex and approximating its vertices. Affine reduction gives the stated count since one coordinate is constant \cite[Corollary 2]{cubature}.

Attach a fresh independent uniform direction to this discrete radius. The code is centered white since its second radial moment is $d$. Symmetry kills the imaginary parts. Rotational invariance gives exactly the desired transform for every direction at every knot. At each probe, the mean squared empirical residual is therefore $(1-e^{-t_j^2})/N$, exactly as under the Gaussian. Markov's inequality gives admission of both laws, even conditional on any directions drawn independently of the examples.

\clearpage
\lead{A task that sees the missing radii.}
The Gaussian radius has density proportional to $r^{d-1}e^{-r^2/2}$ on $r>0$. Its maximum is at $r_0=\sqrt{d-1}$, including the boundary for $d=1$. To the right of the maximum the log density has second derivative at least $-2$ and first derivative zero at $r_0$. On $[r_0,r_0+1]$ the density is at least its maximum divided by $e$. Integration bounds the maximum by $e$.

Let $S$ be the union of the selected spheres. Its Euclidean distance function is the distance of the radius to the selected radii. With $a=1/(4e(J+2))$, the Gaussian mass within distance $a$ of $S$ is at most $2ae(J+2)=1/2$. Use the two menus in the proof of Theorem~\ref{th:dimension} with $f(z)=\min(s/2,\mathrm{dist}(z,S))$. The discrete radial code pays zero for $f$ and the Gaussian pays at least $\min(s/2,a)/2$. Independent coupling and the range bound give the upper bound.\proofdone

\lead{How large is the gap?}
The example in TG \cite[Section~12]{tg} uses ten spheres in three
dimensions to show a positive gap. Here, with $s=1$ and eight
positive knots, each of the three worst changes is at least
$1/(80e)$ in every dimension. The next result uses the actual
knots to improve the three-dimensional bound.
\lead{What can be changed in the validation design?}
A different set of directions alone leaves the witness intact. Drawing fresh continuous frequencies as in Theorem~\ref{th:fresh} removes the exact obstruction at population level. Another possibility is to refine the quadrature. If the law of $|T|$ couples to the discrete radial weights with root mean square error $a$, the population root mean square grid residual averaged over uniform directions differs from $D$ by at most $2a$. Indeed for any unit direction $\theta$ and white law,
\[
 |\widehat\mu(t\theta)-\widehat\mu(t'\theta)|
 \le |t-t'|\,\E|\theta^\top Z|\le |t-t'| .
\]
Apply the same bound to the target and use the triangle inequality in the coupled space. The variance argument in Theorem~\ref{th:fresh} applies to the entire weighted squared residual of one direction, which still lies in $[0,4]$. Thus $v+2a$ replaces $v$ in the upper estimate for a calibrated grid. The lower estimate above need not be sharp in the number of knots. None of these validation results controls the optimization dynamics of a training penalty.

\clearpage
\topic{A checkable example}{Ten spheres that pass the 17-knot test}
Das and Chaudhari \cite{polarreg} examine how SIGReg behaves on low-rank features and its interaction with alignment. The following example has identity covariance. The discrepancy vanishes on the prescribed spheres before any direction sampling. The proof includes a small rational computation that can be repeated without optimizing an encoder.

\result{th:shells}{Corollary}{A one-eighth gap for the LeJEPA grid in three dimensions}
In Theorem~\ref{th:radii} take $d=3$, $s=1$, and positive knots $t_j=5j/8$ for $1\le j\le8$. Each of the three worst changes is at least $1/8$, for every $N,M$ at the stated tolerance. The same lower bounds hold if the grid transform is required to match exactly in every direction.

\lead{Proof.} Prescribe radii $r_k=k/2$, $1\le k\le10$. A uniform direction in three dimensions has first coordinate uniform on $[-1,1]$ by sphere area in polar coordinates. Thus the $k$th column of the moment matrix $A$ and the target $b$ are
\[
 (1,r_k^2,(\sin(t_jr_k)/(t_jr_k))_{j=1}^8)^\top,\qquad
 (1,3,(e^{-t_j^2/2})_{j=1}^8)^\top .
\]
Here is a reproducible certificate that $Aw=b$ has a positive solution. For both $\sin(x)/x$ and $\exp(-y)$ sum terms numbered 0 through 80 in their power series in $x^2$ and $y$, then round down to multiples of $10^{-40}$. The alternating tails are bounded by $25^{162}/163!$ and $(25/2)^{81}/81!$ respectively. Each entry error is below $\eta=10^{-29}$ including rounding. Augment the rounded matrix by $[I\mid\widetilde b]$. In each pivot column swap in the first remaining nonzero row, divide by its pivot, then clear that column in all other rows. Exact rational arithmetic gives
\[
 \norm{\widetilde A^{-1}}_\infty<1700,\qquad
 1/20000<(\widetilde A^{-1}\widetilde b)_k<1 .
\]
The matrix norm is maximum absolute row sum. Since $17000\eta<1$, the inverse series bounds the solution change in maximum norm by $1700\cdot11\eta/(1-17000\eta)<10^{-23}$. Thus the exact weights are positive and sum to one.

The clipped distance to these ten spheres dominates the distance of the radius to $\tfrac12\mathbb Z$. This latter function has the absolutely convergent triangle series
\[
 \tfrac18-\pi^{-2}\sum_{j\ge1,\ j\ {\rm odd}}j^{-2}\cos(4\pi j r)
\]
by integrating its two linear pieces. Under the Gaussian radius in dimension three, $\E\cos(tR)=(1-t^2)e^{-t^2/2}$ by twice differentiating the scalar Gaussian transform. All the displayed cosine expectations are negative. The two menus in the proof of Theorem~\ref{th:dimension} give the claim.\proofdone

\partpage{Interpretation}{What changes when the grid is refined?}\label{sec:limits}
The ten-sphere example satisfies the population equalities for an infinite number of directions. Yet the untested frequency $2\pi$ gives zero on every selected radius and $e^{-2\pi^2}$ under the Gaussian. The difference is tiny. Distance to the spheres is much more sensitive. A distribution check and a downstream decision can weigh the same error very differently.

\begin{center}
\begin{tikzpicture}[x=2.45cm,y=7.2cm]
 \draw[slate,thin] (0,0)--(5.28,0);
 \foreach \x in {0,1,2,3,4,5}{
   \node[below,slate,font=\small] at (\x,-.01) {\x};
 }
 \foreach \y in {.1,.2,.3}{
   \draw[line] (0,\y)--(5.25,\y);
   \node[left,slate,font=\footnotesize] at (0,\y) {\y};
 }
 \draw[sea,line width=1.1pt,samples=100,domain=0:5.25] plot(\x,{.39894228*\x*\x*exp(-\x*\x/2)});
 \foreach \x/\y in {.5/.088009642,1/.241996089,1.5/.291362522,2/.216044797,2.5/.109446722,3/.040004838,3.5/.010575344,4/.002234387,4.5/.000267062,5/.000058597}{
  \draw[rust] (\x,0)--(\x,\y);
  \fill[rust] (\x,\y) circle[radius=1.9pt];
 }
 \node[anchor=west,fill=white,text=rust,font=\footnotesize] at (2.75,.28) {Mass on each sphere};
 \node[anchor=west,fill=white,text=sea,font=\footnotesize] at (2.75,.20) {Gaussian radial density $\times\,0.5$};
 \node[anchor=west,slate,font=\small] at (5.1,-.035) {radius};
\end{tikzpicture}
\end{center}
{\small\color{slate}Figure 1. The line is a scaled density. The ten masses in radius order, rounded to nine places, are
\par\centering\footnotesize\ttfamily
.088009642\quad .241996089\quad .291362522\quad .216044797\quad .109446722\\
.040004838\quad .010575344\quad .002234387\quad .000267062\quad .000058597\par}
\lead{Three different statements about a test.}\par
\begin{tabularx}{\linewidth}{@{}p{.29\linewidth}Y@{}}
\toprule
Quantity & What the example implies\\
\midrule
Grid population loss & Zero, even if directions are integrated exactly.\\
Expected empirical loss & Exactly the Gaussian expectation, for every batch size, including a deterministic rescaling.\\
Law of the empirical loss & Equality is not asserted. Its higher moments can depend on untested combinations of frequencies.\\
\bottomrule
\end{tabularx}

\lead{From worst changes to task intervals.}
If $U_0$ bounds all three changes, an exact Gaussian benchmark yields, for each fixed task system,
\[
 \max(0,E_\nu^*-U_0)\le E_{\mathcal A}^*\le E_\nu^*,\qquad
 |\Gamma_{\mathcal A}-\Gamma_\nu|\le U_0 .
\]
One may intersect with $[0,s]$ and use any certified intervals for the benchmarks. With the continuous population criterion take $U_0=\min(s,16b_d(\epsilon))$. Thus for $s=1$ this upper bound only improves on the loss range if $\log(1/\epsilon)>256d^2-d$. At the joint validation tolerance, $v\ge1/\sqrt{\min(N,M)}$, so even a nontrivial upper bound here requires $\log\min(N,M)>512d^2-2d$. This limitation of the constants says little about an individual task.

\lead{Open problems.}
At the smaller sample-based tolerance, the sharp probe dependence for subpolynomial $M$ is unresolved. For a varying radial grid we do not determine the optimal dependence on the knots. The task menus used to measure the worst losses can encode distances to complicated sets. An actual decoder may exclude those tasks. No result here estimates the performance of a trained network.

\partpage{A fixed task count}{Does the number of tasks matter?}
We return to arbitrary $\nu$ and $\mathcal A$. Fix $m\ge2$ and average the losses. Keep the input law fixed as well. Let $a$ and $b$ be the suprema of $\Delta\Gamma$ and $-\Delta\Gamma$ over these menus. The worst change in $E^*$ remains $t=t_s$ by Theorem~\ref{th:price}. To study sharing, we need two numbers per loss.

For any admissible single cost $c(U,Z)$ write $p(c)$ and $q(c)$ for its infimal expected values over encoders with law in $\mathcal A$ and with law $\nu$, respectively. Put $g=q-p$, $\beta=1-1/m$ and use bars for averages.

\result{th:fixed}{Theorem}{Two formulas for a fixed law class}
With subscripts denoting evaluation at $c_i$,
\[
\begin{aligned}
 a&=\sup_c\min\{g,\ \beta(s-p)\},\\
 b&=\sup_{c_1,\ldots,c_m}
 \min\left\{\bar g,\ \beta s+\tfrac1m\min_i p_i-\bar p\right\}.
\end{aligned}
\]
In particular $a\le b$, with equality for $m=2$.

\lead{Proof.} Suppress stars and write $I_{i,F}$ for a private optimum under $F=\mathcal A$ or $\nu$. Trying the cheapest private decision up to arbitrarily small error gives $E_F\le\beta s+\min_i I_{i,F}/m$. Consequently
\[
 \Delta\Gamma\le\beta(s-I_\nu)-E_{\mathcal A}+I_{\mathcal A}
 \le\beta(s-E_{\mathcal A}).
\]
Take a mode within $\delta$ of $E_{\mathcal A}$ and average its costs to get $c$. Then $p\le E_{\mathcal A}+\delta$, $q\ge E_\nu$. Thus $\Delta\Gamma$ is at most the first minimum plus $\delta$. Conversely offer $c$ on all tasks and, for each task, a mode charging $p$ there and $s$ elsewhere. Both private baselines are $p$. The common cost goes from $p$ to $\min(q,\beta s+p/m)$.

For the other sign take one mode per task within $\delta$ of $I_{i,\mathcal A}$ and retain its cost $c_i$ on that task. Then $-\Delta\Gamma\le\Delta I\le\bar g+\delta$ and $-\Delta\Gamma\le\Gamma_{\mathcal A}\le\beta s+\min_i p_i/m-\bar p+\delta$. Send $\delta$ to zero.

\clearpage
\lead{Realizing a decrease.}
Set $H=\beta s+\min_i p_i/m\ge\bar p$. Interpolating from $(p_i)$ to $(q_i)$ gives constants $k_i\in[p_i,q_i]$ with $\bar k=\min(\bar q,H)$. Offer those constants together as one mode. Also offer, for each $i$, a mode charging $c_i$ there and $s$ elsewhere. Each such mode averages at least $H$. The common optimum stays at $\bar k$ while the private baseline rises from $\bar p$ to $\bar k$.

Repeating one cost gives $b\ge a$. For $m=2$ the second entry of the minimum for $b$ is $(s-\max_i p_i)/2$. Choosing the cost with larger $g_i$ in the formula for $a$ does at least as well.\proofdone

\topic{The attainable pairs}{Which changes can occur together?}
Now allow the law of $U$, the target $\nu$ and the class $\mathcal A$ to vary at fixed $t,s,m$. We still optimize the two signs over possibly different menus on the \emph{same} instance.

\result{th:region}{Theorem}{Exact region for the two changes}
For $t=0$ the only pair is $(0,0)$. For $0<t\le s$ the possible pairs are exactly
\[
 \frac{(m-1)st}{(m-1)s+t}\le a\le\min(t,\beta s),\qquad
 a\le b\le a+\frac1m\max_{0\le l\le m-1}D_l,
\]
where $l$ is integral and
\[
 y=s-a/\beta,\qquad D_l=\min\left\{l(t-a),\
             (m-1-l)\frac{ay}{a+y}\right\}.
\]
Already a constant input and three laws on a line suffice. For every $m\ge3$ and $0<t<s$ a strict gap is possible. Choose $a$ at its lower endpoint and $l=1$.

\lead{Proof.} The upper bound on $a$ follows from Theorem~\ref{th:fixed}. Use a transport potential with $g$ near $t$ as in Theorem~\ref{th:price}. Scaling it by $\lambda=\beta s/(\beta s+g/m)$ makes both entries for $a$ at least $\lambda g$ since $p+g\le s$. Pass to the limit. Conversely if any $g>a$, apply that same minimum to $\lambda c$ for $\lambda$ just above $a/g$. Then $\beta(s-\lambda p)\le a$. Taking the limit gives
\[
                     p\ge yg/a\qquad (g>a).
\]

\clearpage
\lead{Counting the tasks that improve by more than $a$.}
For the second formula of Theorem~\ref{th:fixed} to exceed $a$, at least one $g_i$ must exceed $a$ and at least one $p_i$ must be below $y$. Indeed the second entry is $\beta s$ minus $1/m$ times the sum of all $p_i$ except one minimum. That minimum cannot belong to $J=\{i:g_i>a\}$ by the scaling inequality. Write $l=|J|$ and $D=\sum_{i\in J}(g_i-a)$. Then $1\le l<m$ and $D\le l(t-a)$. The excess above $a$, multiplied by $m$, is at most
\[
 \min\{D,\ (m-1-l)y-yD/a\}\le D_l .
\]
Here the second term subtracts at least $ly+yD/a$ from $(m-1)y$. The two lines meet at $D=(m-1-l)ay/(a+y)$. This proves the bound.

\lead{Filling the entire interval.}
Take $U$ constant, $\nu=\delta_0$, $v=a/(a+y)$ and $v\le w\le1$. Use the three laws
\[
 \nu,\qquad \mu=(1-v)\nu+v\delta_{t/v},\qquad
 \eta_w=(1-w)\nu+w\delta_{-a/w}.
\]
The bound on $a$ gives $a\le t\le vs$, so the capped radius is $t$. If $p$ comes from $\eta_w$ then $g\le a$. If it comes from $\mu$, then $p\ge(1-v)q$, hence $p\ge yg/a$. These inequalities bound the first formula by $a$. For each $0\le h\le t$ use
\[
 c(z)=(h/t)\rho_s(z,t/v).
\]
It has $q=h/v$, $p=yh/a$ and $g=h$, since its value at the negative atom is at least its value at zero. Taking $h=a$ realizes the claimed positive radius.

At $w=v$ all costs satisfy $p\ge yg/a$. If $\bar g>a$ then $\bar p\ge y$, so $\beta s+\min_i p_i/m-\bar p\le\beta(s-\bar p)\le a$. Thus $b=a$. At $w=1$ take $m-l$ copies of $\rho_s(z,-a)$, with $p=0,g=a$, and $l\ge1$ copies of the displayed cost with $h=a+D_l/l$. The two entries are at least $a+D_l/m$, attaining the upper bound for a maximizing $l$. Finally, for $w\le w'$ couple the moving atoms on mass $w$. Their displacement costs $a(w'-w)/w'$, and the residual mass costs at most $s(w'-w)$. Thus $p$ is uniformly continuous across costs. The formula for $b$ gives continuity and every intermediate value. Taking the convex hull of the laws changes neither $p$ nor $t$, by linearity and convexity respectively.\proofdone

\clearpage
\topic{Input information}{What happens when the input carries labels?}\label{sec:bits}
\lead{An atomless input.}
For a fixed atomless input law, both radii equal $\min(t,\beta s)$ for every law class. Realize any $\mu\in\mathcal A$ as the law of $X=X(U)$ and use the reconstruction cost $\rho_s(X,Z)$. Then $p=0$ and $q=W_s^{\rm cap}(\mu,\nu)$, since any coupling disintegrates into a kernel given $X$. Apply Theorem~\ref{th:fixed} and let the distance tend to $t$. This also works whenever such near-extremal laws are functions of the input. A standard atomless probability space supports a uniform variable and hence a sample from any Borel probability on $\R^d$.

\lead{Deterministic encoders.}
For atomless $U$ every infimum in this paper is unchanged if encoders are measurable functions. Fix a mode and a kernel. Partition a compact code set of probability at least $1-\delta$ into finitely many Borel cells of diameter at most $\delta$. At one representative per cell, round each task cost down on a mesh of width $\delta$. Partition the input by the finite vector of rounded values. On each positive-mass input cell, realize the original conditional code law by a measurable function of the atomless input there. Ignore null cells. This preserves the joint law of the input cell and code exactly.

Couple the old and new observations to share that cell and the same code. On the compact set the task cost changes by at most $3\delta$ by rounding and the two distances to the representative. The tail adds at most $s\delta$ in expectation. Send $\delta$ to zero for each fixed mode before taking infima. This argument concerns infima and permits arbitrary measurable functions. Compare the classical transport result in \cite{pratelli}.

\lead{Two fixed labels.}
Take independent fair bits $B_1,B_2$ and absolute prediction losses with all pairs of 1-Lipschitz readers into $[0,1]$. For the uniform code laws on the four corners of $[0,1]^2$, on the two diagonal corners, and at zero alone, respectively, $(E^*,I^*)$ is
\[
                 (0,0),\qquad(1/4,0),\qquad(1/2,1/2).
\]
For two codes, rounding each prediction to an optimal bit cannot hurt, since risk is affine in that prediction. Any two bit pairs miss at least two of four equally likely inputs, each in at least one coordinate. For either the mean or maximum, choose one bit uniformly and repeat it. Both risks are $1/4$ and the code law is uniform. Each private code repeats its own bit. Readers on these finite sets extend by Lipschitz extension and clipping. Restricting each adjacent pair of laws to the latter therefore moves $\Gamma$ by $+1/4$, then $-1/4$.

\clearpage
\topic{Related work}{Which parts use earlier results?}
\lead{Transport and representation.}
Output-constrained coding \cite{outputlaw} fixes a reproduction law. Here the law is imposed on a representation shared before an eventual task choice. The transport argument in Theorem~\ref{th:price} uses classical duality. The additional comparison keeps the same restriction on all private optima, so that a change in the sharing price can have either sign.

\lead{Inverse estimates.}
Vayer and Gribonval \cite{vayer} relate Wasserstein distances to kernel norms under model restrictions. Quantitative projection theorems \cite{cramerwold} compare a high-dimensional law with its one-dimensional marginals using transport distances. The error tested here is a root mean square of characteristic-function discrepancies with Gaussian radial frequencies. Logarithmic scales are familiar in supersmooth deconvolution \cite{dedecker}. Our upper and lower estimates keep the target fixed, retain exact first and second moments, and specify constants uniform over dimension.

\lead{Projection tests.}
The spectral support criterion of Sriperumbudur et al.\ \cite{support} already implies that a finite union of frequency spheres cannot distinguish all laws. Chwialkowski et al.\ \cite[Proposition 1]{analytic} exhibit alternatives that finite random frequency tests can miss. Neither observation requires a Gaussian target or a downstream risk calculation. Choi and Kim \cite{choikim} analyze random Fourier features in two-sample testing. We instead specify a one-sample probability of admission and optimize task costs within the resulting deterministic class. The number of sampled frequencies enters both the analysis and, for one bound, the chosen tolerance.

\lead{What is special about the LeJEPA grid?}
The example uses Algorithm 1 in \cite{jepa}. The released 17-point rule on $[0,3]$ has sixteen positive radii. The ten weights here certify only the symmetric rule. Das and Chaudhari \cite{polarreg} already investigate failures of Gaussian matching, including low-rank features. The example here has full covariance rank and agrees with the target in all directions at the chosen radii. Positive cubature is classical \cite{cubature}. The explicit three-dimensional witness additionally prescribes the radii and certifies all weights, which permits a task calculation with no fitted parameters.

\lead{Origin and verification.}
The joint and private baselines come from \cite{tg}. Here the constraint acts on a code law. The fixed-task region refines the variable-count result. The scripts \texttt{check\_sampling.py}, \texttt{verify\_independent.py} and \texttt{verify\_fixed.py} check selected calculations. OpenAI Codex assisted with derivations and writing. Claude Opus contributed the fixed-count variational formulas and the two-bit illustration during a separate model review. These checks do not constitute peer review.

\partpage{A fixed menu}{Which losses can detect a change of law?}
Theorem~\ref{th:price} allows adversarial tasks. Fix instead finitely
many reader modes and the original costs. For mode $a$, let $X_a$ be
the closure of its risk vectors at law $\nu$. Put $X=\bigcup_a X_a$
and let $Y$ close the union of all risks permitted by $\mathcal A$.
A kernel may mix within a mode. A decision must name one mode.

\lead{A menu-specific certificate.}
Write $P=\{w\ge0:\sum_j w_j\le1\}$ and
$\ell_a(w)=\inf_{Z\sim\nu}\E\sum_j w_jc_{j,a}(U,Z)$, taking the
infimum over kernels. For $F$ ranging over nondecreasing
$1$-Lipschitz functions in the sup norm,
\[
 e:=\sup_F\Delta E^*
   =\max_{y\in Y}\min_a\max_{w\in P}\{\ell_a(w)-w^\top y\}
   \le t_s .
\]
For finite alphabets the inner test is a transportation problem
with a common upper bound on all task excesses. If
$\delta$ is the largest increase in a private minimum, then for
every such $F$,
$-\delta\le\Delta\Gamma\le e$.

\lead{Proof.}
All sets are compact and $X_a$ is convex since kernels of the same
marginal can mix. Let $D(x,y)=\max_j(x_j-y_j)_+$. For $y$ minimizing
$F$ on $Y$, monotonicity at $x\vee y$ and Lipschitz continuity give
$F(x)-F(y)\le D(x,y)$. Conversely choose $y$ maximizing
$\min_{x\in X}D(x,y)$ and take $F=D(\cdot,y)$. Its minimum on $Y$
is zero. For each mode, interchange minimum over $X_a$ and maximum
over $P$ in $D(x,y)=\max_{w\in P}w^\top(x-y)$ by bilinear minimax.
The common transport in Theorem~\ref{th:price} costs at most $t_s$
in each coordinate, also on taking closures. Subtracting the private
change, between zero and $\delta$, gives the last bounds.
\hfill$\square$

\lead{Why the price may depend on the mode.}
Take one input, $s=1$, $\nu=\delta_0$ and allow also $\delta_1$.
At zero two modes cost $(0,1)$ and $(1,0)$. At one both cost
$(1/2,1/2)$. Interpolate linearly and extend constantly outside the
interval. Then $t_s=1$ whereas $e=1/2$, attained by the maximum
loss. The private minima stay zero. Putting the maximum over
weights before the minimum over modes gives zero everywhere,
since the midpoint is in $\conv X$. It would silently permit a
public lottery over modes.

\clearpage
\phantomsection\label{sec:refs}\markboth{References}{References}
\pdfbookmark[1]{References}{bibliography}
\end{document}